\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Simple Binary Orthogonal Arrays Within One of the Krawtchouk Covering-Radius Bound},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\ind}{\mathbf1}

\newcommand{\Bin}{\operatorname{Bin}}

\title[Simple Binary Orthogonal Arrays and Covering Radius]{Simple Binary Orthogonal Arrays Within One of the Krawtchouk Covering-Radius Bound}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
We prove that for sufficiently large $N$, every strength $1\le k\le 10^{-5}N$, and every admissible cardinality $m$ divisible by $2^k$ in the range $D^{35}\le m\le 2^{\beta N/2}$ (where $D=\sum_{i=0}^k\binom{N}{i}$ and $256\sqrt{k/N}\le\beta\le1$), there exists a simple (distinct-row) binary orthogonal array $C\subseteq\{0,1\}^N$ of strength $k$ and size $m$ with covering radius $R(C)\ge\lfloor u-\beta\rfloor\ge U-1$, within one integer of the universal Krawtchouk upper bound $U=\lfloor u\rfloor$. For $k=o(N)$, this yields simple arrays of size $\exp(O(k\log(N/k)))$ matching the orthogonality lower bound order, and achieves exact attainment $R(C)=U$ along unbounded strengths whenever the fractional part $u-\lfloor u\rfloor$ exceeds $\beta$. The proof combines a spectral-edge shift estimate yielding positive mass in every permitted weight layer with disjoint coordinate-cube Walsh switches that round fractional weights to exact integer subsets without losing distinctness.
\end{abstract}

\maketitle

\section{Statement}
A simple binary orthogonal array of strength $k$ is a set
$C\subseteq\{0,1\}^N$ of distinct rows with every pattern on any
$s\le k$ coordinates occurring exactly $|C|/2^s$ times. Its covering
radius is $R(C)=\max_y\min_{x\in C}d_H(x,y)$.
Set $D=\sum_{i=0}^k\binom Ni$, $r=\lfloor(k-1)/2\rfloor$,
$M=N-\ind_{\{k\text{ even}\}}$. Write $J$ for the symmetric
tridiagonal matrix on $0,\ldots,r$ with zero diagonal and upper
diagonal $J_{j,j+1}=\sqrt{(j+1)(M-j)}/2$. Write $u=M/2-\lambda_{\max}(J)$
and $U=\lfloor u\rfloor$.

\begin{theorem}\label{simple}
For sufficiently large $N$, take any integer $1\le k\le10^{-5}N$.
Choose a real $\beta$ and integer $m$ with
\[
 256\sqrt{k/N}\le\beta\le1,\qquad
 D^{35}\le m\le 2^{\beta N/2},\qquad 2^k\mid m .
\]
There is a simple binary orthogonal array of strength $k$ and size
$m$ with every row of weight at least $L=\lfloor u-\beta\rfloor$.
Consequently
\[
       U-1\le L\le R(C)\le U .
\]
The last inequality holds for all binary $k$-wise uniform laws.
\end{theorem}

Taking $\beta=1$ gives the one-integer assertion. If
$u-\lfloor u\rfloor\ge\beta$, the optimum is exactly $U$. The size
range is nonempty by the estimates in Section~2. No linearity is imposed.
The numerical constants are conservative.

\section{Layer moments}
Write $\Phi_b$ for expectation under $\Bin(b,1/2)$. Put
$H=\lfloor(1-\beta/8)N\rfloor$ and $I=[L,H]\cap\mathbb Z$.
The row-sum bound $\lambda_{\max}(J)\le\sqrt{rM}$ gives
$N/4\le L\le N/2$. In particular $H-L\ge k$.
For $x=k/N\le10^{-5}$ we use
\[
  2^k\le D,\qquad
  \log_2 D\le Nx\log_2(e/x)\le 0.005\,\beta N .                 \tag{1}
\]
The lower bound counts subsets of the first $k$ indices. The upper
bound follows by evaluating $(1+x)^N$ and using that
$\sqrt x\log_2(e/x)$ increases in this range. Since $D\ge N+1$,
$\beta N\to\infty$ and $2^k D^{35}\le2^{0.18\beta N}$.

A law of weights agreeing with $\Phi_N$ through degree $k$ gives a
$k$-wise uniform law by drawing uniformly within each weight.
Indeed, for weight $w$ a prescribed pattern of $a$ ones and $b$
zeros has conditional probability $(w)_a(N-w)_b/(N)_{a+b}$, with
falling factorials. Conversely the moments of distance to any fixed
word match $\Phi_N$ through $k$ by expanding products of indicators.

The orthonormal polynomials $e_j$ at length $M$ are the coefficients
of $z^j$ in
\[
             F(z,x)=(1+z)^x(1-z)^{M-x}
\]
divided by $\sqrt{\binom Mj}$. Indeed $\Phi_M[F(z,X)F(w,X)]
=(1+zw)^M$. Differentiation gives
$(1-z^2)\partial_zF=(2x-M-Mz)F$. Thus multiplication by $X$
compressed to degree $r$ has matrix $MI/2+J$ (here the identity
matrix is denoted by $I$). The least eigenvalue is $u$ since
alternating signs conjugate $J$ to $-J$. The recurrence identifies
$u$ as the smallest zero of $e_{r+1}$.

If all distances to some word are at least $a$, test with
$(X-a)P(X)^2$ for $\deg P\le r$ at odd $k$. At even $k$ include
a factor $N-X$ and use
\[
          \Phi_N[(N-X)f(X)]=(N/2)\Phi_{N-1}f(X).                \tag{2}
\]
In each case nonnegativity forces $a\le u$, proving the upper bound.
The construction requires positivity for pairs of consecutive integer
roots in place of squares.

\section{A shift estimate at the spectral edge}
On polynomials through degree $r$ define $A e_0=0$ and
$A e_j=\sqrt{j/(M-j+1)}\,e_{j-1}$. The translation $SP(X)=P(X+1)$
acts by $S=(I+A)(I-A)^{-1}$, since translation multiplies $F$
by $(1+z)/(1-z)$. We use the norm $\|P\|_Q^2=P^\top QP$ in the
coefficient basis.

\begin{lemma}\label{shift}
For $Q=aI\pm J$ with $Q\succeq \beta I$, or for $Q=I$,
\[
   \|A\|_Q\le1/10,\qquad
   \|S\|_Q\le11/9,\qquad
   \tfrac9{11}\|P\|_Q^2\le P^\top QSP\le \tfrac{11}9\|P\|_Q^2.
\]
\end{lemma}
\begin{proof}
Set $t^2=r/(M-r+1)$ and $\Gamma=t^2I-A^\top A$ with diagonal
$\gamma_j=t^2-j/(M-j+1)$. The matrix
\[
           t^2 Q-A^\top Q A-\sqrt\Gamma\,Q\sqrt\Gamma
\]
has zero diagonal. For $Q=aI\pm J$ its upper diagonal is
\[
       \pm J_{j,j+1}
       \left(t^2-\frac j{M-j}-\sqrt{\gamma_j\gamma_{j+1}}\right).
\]
Indeed the $(j,j+1)$ entry of $A^\top JA$ is $jJ_{j,j+1}/(M-j)$.
Both terms in the difference in parentheses lie in
$[\gamma_{j+1},\gamma_j]$, of length at most $2/M$. Row sums
therefore bound the operator norm by $2\sqrt{r/M}$. As the
subtracted congruence is positive semidefinite,
\[
 \|A\|_Q^2\le t^2+2\sqrt{r/M}/\beta
       \le 0.00002+2/256<1/100.
\]
Here $r/M\le k/N$. For $Q=I$ the norm is just $t$. The claimed
bound for $S$ follows from the inverse series. Put $P=(I-A)f$.
Then $P^\top QSP=\|f\|_Q^2-\|Af\|_Q^2$ by symmetry. Its lower
bound follows by comparing $\|P\|_Q$ with $\|f\|_Q+\|Af\|_Q$.
The upper bound follows from Cauchy--Schwarz.
\end{proof}
The term $\sqrt\Gamma\,Q\sqrt\Gamma$ allows the comparison to
remain uniform when the distance from the spectral edge is small.

\section{Positive mass in every allowed layer}
\begin{lemma}\label{positive}
There is a probability on the integer weights in $I$ matching $\Phi_N$
through degree $k$ with mass at least $D^{-6}$ at each weight.
\end{lemma}
\begin{proof}
Normalize a polynomial nonnegative on $I$ of degree at most $k$
by setting its sum there equal to one. The section is compact by
interpolation. At a vertex at least $k$ distinct grid roots are
necessary, since otherwise a nonzero perturbation preserving those
roots and the sum is possible in both directions. The roots are thus
simple. Each interior run of roots is even in length by the signs on
both sides. Pair consecutive roots, leaving only possible endpoints.
This is the integer moment criterion of~\cite{I}.

For odd $k$ the extreme tests up to scaling are
$(X-L)P(X)P(X+1)$ and $(H-X)P(X)P(X+1)$, with $\deg P=r$.
The corresponding compressed linear forms have matrices
$Q=(M/2-L)I+J$ and $(H-M/2)I-J$, each at least $\beta I$.
Lemma~\ref{shift} gives expectation at least
$(9/11)\beta\Phi_M[P^2]$ in both cases.

For even $k$ the tests consisting entirely of pairs have form
$P(X)P(X+1)$ with $\deg P=r+1$ at length $N$. The translation
formula there has lowering norm $\sqrt{(r+1)/(N-r)}<1/10$.
The final argument of Lemma~\ref{shift} with identity matrix
gives expectation at least $(9/11)\Phi_N[P^2]$.

The remaining even tests are
$(H-X)(X-L)P(X)P(X+1)$ with $\deg P=r$. Put
\[
  F_b(P)=\Phi_b[(X-L)P(X)P(X+1)],\qquad Q=(M/2-L)I+J .
\]
Then $F_M(P)\ge(9/11)\|P\|_Q^2$. Splitting off the last Bernoulli
trial at $N=M+1$ gives the exact identity
\[
 2F_N(P)=F_M(P)+F_M(SP)+\Phi_M[(SP)(S^2P)].
\]
Use Lemma~\ref{shift} for $Q$ and for the identity. The last two
terms together are at most
$(11/9)(1+1/\beta)\|SP\|_Q^2$. Consequently
\[
     F_N(P)\le\tfrac12[1+(11/9)^4(1+1/\beta)]F_M(P)
                       \le (3/\beta)F_M(P).
\]

By (2) the required expectation is
\[
  (N/2)F_M(P)-(N-H)F_N(P)\ge (N/10) F_M(P)
\]
for sufficiently large $N$, since $N-H\le\beta N/8+1$ and
$\beta N\to\infty$.

For each test use the corresponding reference length $b=M$ or $N$
and normalize $\Phi_b[P^2]=1$. For $w\in I$, both $w$ and $w+1$
are in $[0,b]$. The coefficient formula for $e_j$ at this length gives
$|e_j(w)|\le\sqrt{\binom bj}$, also at $w+1$. Hence each normalized
test is at most $N^2D$ on $I$ by Cauchy--Schwarz. Subtracting mass
$D^{-6}$ at each weight from $\Phi_N$ costs at most
$(N+1)N^2D^{-5}\le D^{-2}=o(\beta)$ on each such test. All
expectations stay nonnegative. By finite-dimensional separation the
remaining functional is a nonnegative combination of evaluations on
$I$, since their finitely generated cone is closed. Restoring the
subtracted mass proves the lemma.
\end{proof}

Lift this probability uniformly within each layer to a $k$-wise
uniform law $\mu$. We shall use the bounds
\[
 \mu(x)\ge D^{-6}2^{-N}\quad(|x|\in I),\qquad
 \max_x\mu(x)\le 2^{-0.53\beta N}.                              \tag{3}
\]
Indeed each allowed weight fraction lies in $[\beta/8,1-\beta/8]$.
For the binary entropy function $h_2$,
$\binom Nw\ge2^{Nh_2(w/N)}/(N+1)$ by considering the modal mass
at parameter $w/N$. Concavity gives
$h_2(\beta/8)\ge\beta h_2(1/8)>0.54\beta$. The logarithmic loss
is uniform since $\beta N\ge256\sqrt N$.

\section{Disjoint cubes for exact corrections}
Let $\chi_T(x)=(-1)^{\sum_{j\in T}x_j}$ and let $V(x)$ list the
$D$ characters with $|T|\le k$, starting with the constant. We want
a subset with vector sum $m e_{\varnothing}$. For each $S$ of size
$s\le k$ and each sign $\sigma=\pm1$ reserve an ordered list of
$B=D^{10}$ cubes with $S$ free. A base $y$ has zero bits on $S$.
Its cube comprises all ways of setting those bits. The bases will be
drawn from $\mu$ conditional on those zeros. Every vertex therefore
has weight at least $L$, though some can have weight above $H$.

We can choose all $2DB$ cubes disjoint so that, for every list,
every strict superset $T$ of $S$ of size at most $k$, and every
prefix of length $a\le B$,
\[
                 \left|\sum_{j=1}^a\chi_{T\setminus S}(y_j)\right|
                  \le D^6 .                                     \tag{4}
\]
Indeed use independent bases. Conditional on the specified zeros,
each outside character in (4) has mean zero by $k$-wise uniformity.
Hoeffding's inequality bounds the failure probability of a fixed
prefix by $2\exp(-D^2/2)$. There are at most $2D^2B$ tests.
Condition on a first cube. There are at most $2^k$ possible bases
for the second cube to intersect that cube, one per vertex. A base
atom is bounded by $2^k\max_x\mu(x)$. By (1) and (3), a union
bound over pairs costs at most $4D^{24}2^{-0.53\beta N}=o(1)$.

Fix such a system, writing $W$ for the union of its vertices. Thus
$|W|\le 2D^{12}$. Initially select the vertices with $\chi_S=-\sigma$
on each cube from list $(S,\sigma)$. Switching to the complementary
half changes the sum at $T$ by
\[
  \sigma\,2^s\ind_{\{S\subseteq T\}}\chi_{T\setminus S}(y).       \tag{5}
\]
This follows by summing $\sigma\chi_S\chi_T$ on the cube. For
$S=\varnothing$ the two options are the singleton and the empty set.

\section{Absorbing the prescribed choices}
We show that the remaining vertices can meet all targets fractionally.
First,
\[
        G_0=\sum_x\mu(x)V(x)V(x)^\top\succeq D^{-13} I .          \tag{6}
\]
For a real unit vector $b$, the polynomial $f(x)=b^\top V(x)$
has absolute value at least one somewhere by uniform orthogonality.
For any center $y$ the function of the bit flips from $y$ is
multilinear of degree at most $k$. Each coefficient is an alternating
sum of at most $2^k$ values at distance at most $k$ from $y$,
by inclusion and exclusion. There are at most $D$ coefficients.
Thus in every such ball at least one value has magnitude at least $D^{-2}$.

Use centers of weight $\lceil N/2\rceil+k$. Their balls of radius
$k$ lie in the allowed layers. There are at least $2^N/D^2$ centers.
Indeed the central binomial coefficient is at least $2^N/(N+1)$,
and each of the $k$ successive ratios is at least $1/2$. Each
witness belongs to at most $D$ such balls. Hence there are at least
$2^N/D^3$ distinct witnesses. Using (3) and squaring the witness
bound proves (6).

Remove $W$ from the sum defining $G_0$, obtaining $G$. The removed
operator norm is at most $|W|D\max_x\mu(x)=o(D^{-13})$ by (1),(3).
In particular $\|G^{-1}\|\le2D^{13}$. Start with inclusion weights
$m\mu(x)$, which meet the targets before imposing the cube choices.
Let $e$ be the vector of excess caused by fixing the choices on $W$.
Since $m\max\mu<1$, $\|e\|_2\le |W|\sqrt D$. Use off $W$ the weights
\[
           w(x)=\mu(x)\big(m-V(x)^\top G^{-1}e\big).
\]
The total change there is $-e$. Also the correction inside the
parentheses has magnitude at most $4D^{26}=o(m)$. Equations (1)
and (3) give $0\le w(x)\le 1$. Zero weights off the allowed layers
can be fixed at zero.

\section{Integral correction}
Take a vertex of the feasible box with these $D$ linear constraints,
keeping all imposed choices fixed. At most $D$ coordinates are
fractional, since more would admit a two-sided perturbation.
Round these coordinates arbitrarily to zero or one. Each character
sum is within $D$ of its target.

Process the $S$ in increasing cardinality. The current error at $S$
is a multiple of $2^s$. For $s=0$ this is immediate. Otherwise all
proper subsets of $S$ have already been corrected. The sum of
$\prod_{i\in A}x_i$ over current rows is then $m/2^{|A|}$ for every
proper subset $A$ by Fourier inversion. Expanding
$\chi_S=\prod_{i\in S}(1-2x_i)$ proves divisibility, since
$2^s\mid m$ and the remaining term has factor $2^s$.

Switch a prefix of the list of the required sign and length equal to
the absolute error divided by $2^s$. By (5) this corrects $S$ and
leaves all earlier constraints unchanged. Inductively each step is
possible. For a pending $T$, only proper subsets can have contributed
before it is reached. The contribution from each such $S$ has
magnitude at most $2^sD^6$ by (4). Thus the error at the time of
correction is bounded by
\[
          D+3^{|T|}D^6\le D+D^8 < D^{10}.
\]
Each switch changes membership of distinct vertices, all of weight
at least $L$. The final empty character sum gives exactly $m$
rows, and inversion on each set of at most $k$ coordinates gives
the required pattern counts. This proves Theorem~\ref{simple}.

\section{Consequences and limitations}
For $k=o(N)$ we may take the smallest multiple of $2^k$ at least
$D^{35}$. Its logarithm is $O(k\log(N/k))$. If $k\to\infty$ the
logarithmic order is necessary, since the restrictions to the array
of characters of degree at most $\lfloor k/2\rfloor$ are orthogonal,
so their number cannot exceed $m$. In particular these arrays have
rate $(\log_2 m)/N$ tending to zero. The radius deficit is
$(1+o(1))\sqrt{kN/2}$ by the row-sum bound and a unit vector
constant on the final $\lfloor\sqrt r\rfloor$ indices of $J$.

Exact attainment occurs along unbounded strengths. For each $k$
take $N=k^2$ or $k^2+1$. The upper diagonal changes by
$O(\sqrt{k/N})$ entrywise, so $u$ increases by $1/2+o(1)$.
One of the two fractional parts is at least $1/5$ for large $k$.
Take $\beta=1/5$ there.

The following references concern the motivating problem, the
integer test and the size of arrays without the present radius
constraint. Bazzi's third question requires a linear code. None of
the switches is asserted to preserve linearity. The present proof
is existential and gives no efficient sampling procedure.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}